%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\input{metadata}
\input{preamble}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  \input{abstract}
\end{abstract}

\input{manuscript}
\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}

%% file: metadata.tex
\newcommand{\PaperTitle}{Optimal coherent classical shadows for mixed states}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

%% file: preamble.tex
\usepackage{amsmath,amssymb}

%% file: abstract.tex
A single measurement of $N$ copies of an unknown mixed state can be saved as a classical record. Later we are asked to estimate a list of observables. We give a matching upper bound for the three terms in Svetlichnyy's lower bound, including the conjectured dependence on list size and confidence. One measurement serves arbitrarily long lists without advance knowledge of rank, list size, observable norms, error or confidence. The measurement first reads a Young diagram. We keep its first rows and discard only the boxes below a threshold. The discarded systems need never be measured. Their conditional mean lets us prove concentration for the actual output. A Gaussian shift then controls all bounded observables of a given Frobenius norm at once. A second proof of the lower bound uses a random purification weighted by a power of its squared length. It extends the copy law to every fixed accuracy below one for squared norm budget at least four. We determine the copy order through the entire spectral tail transition, including equality, for lists of length at most the reciprocal failure probability. The converse compares two opposite signs of a common tail question after conditioning on the classical record.

%% file: manuscript.tex
\section{A record for questions that arrive later}
For a short list the failure probability must be small for
each individual reading. For a very long list it can be cheaper
to control all readings at once. We show where to switch.
Svetlichnyy~\cite{svet} proved the small-error lower bound.
We also give a proof that reaches errors arbitrarily close to one.

\input{sections/claim}

\subsection{Why keep part of a diagram?}
The purification method~\cite{mixed,keyl} gives a short record
when the diagram has few rows. A single long column can make the
height too large even though it contains few of the systems.
We count the discarded boxes using the decreasing subsequence
description~\cite{ll}.

\input{sections/proof}

\section*{AI use declaration}
The author directed the research. OpenAI coding agents developed
the arguments and drafted the text. Separate AI readers checked the main copy bounds and
the spectral tail transition for short lists. No external peer
review or formal verification has taken place.

%% file: sections/claim.tex
Suppose that a state \(\rho\) of dimension \(d\) and rank at most \(r\) is available now. The questions will arrive later. A question is a Hermitian matrix \(O\) of operator norm at most one. Its answer is \(\operatorname{tr}O\rho\). A single joint measurement on \(N\) copies must produce a classical record that works for every fixed list of \(M\) questions, with no prior knowledge of that list. The questions need not commute.

Write \(O_0=O-I\operatorname{tr}(O)/d\) and assume \(\|O_0\|_F^2\le F\), using the Frobenius norm. We require simultaneous error at most \(\varepsilon\) except with probability \(\delta\). A list selected in response to the record is covered only by our uniform guarantee.

\begin{statementblock}{Theorem}{main}{Copy complexity of a record}

For \(d\ge2\), \(1\le r\le d\), \(1\le F\le d\), \(0<\delta\le1/3\), \(M\ge1\) and \(0<\varepsilon\le c\) for an absolute constant \(c\), put

\[        L=\max\{\log(1/\delta),\min(\log(2M),d\min(r,F))\}.\]

The optimal number of copies, up to universal constants, is

\[        \frac{L}{\varepsilon^2}+
        \min\left\{\frac{\sqrt{r F L}}{\varepsilon},
                    \frac{(F L)^{2/3}}{\varepsilon^{4/3}}\right\}.       \tag{1}\]

For all questions at once take \(L=\max\{\log(1/\delta),d\min(r,F)\}\). There is no restriction on classical record length, computation or the joint measurement.

\end{statementblock}

The lower bound is \href{https://arxiv.org/html/2610.18031v1}{Svetlichnyy, Theorem 3.2 and Appendix E}. For lists above the stated range use a shorter list and pad by repetitions. When \(d\min(r,F)\) is bounded, the precision cost follows already from two nearby qubit rays and a fixed projection. For instance use angles \(\pi/4\pm2\varepsilon\) in one real plane. The answer gap exceeds \(2\varepsilon\) for small \(\varepsilon\), and the squared overlap on \(N\) copies is \(\cos^{2N}(4\varepsilon)\). The binary discrimination bound forces \(N=\Omega(\log(1/\delta)/\varepsilon^2)\).

The upper bound resolves the conjecture following (6) there if the argument below holds. For example take \(\log M\) of order \(\sqrt d\), constant error and confidence, and \(r=F=d\). The conjectured cost has order \(d\). Amplifying the constant-confidence bound separately would cost \(d^{7/6}\) copies. We use one record even in this regime.

%% file: sections/proof.tex
\section{Keep the top rows}\label{sec:1}

Look first at a diagram of height \(h\). One can put the state into a symmetric space by appending a system of dimension \(h\) per copy. Estimating on that larger space incurs a variance term proportional to \(h\). The height usually has order at most \(\sqrt N\), but rejecting every taller diagram would preclude very high confidence. We discard only the boxes below row \(K\). This preserves almost the whole diagram even when one column is unusually long.

We specify the representation facts used here. In Schur-Weyl duality the \(N\)-fold tensor power splits into \(V_\lambda^d\otimes S_\lambda\) for partitions \(\lambda\) of \(N\) with at most \(d\) rows. The first factor carries the polynomial representation of matrices, the second the irreducible permutation representation. Measuring \(\lambda\) on \(\rho^{\otimes N}\) gives height at most \(r\). The second factor is maximally mixed, independent of the first. For background on this measurement and random purification see \href{https://arxiv.org/html/2511.15806}{Pelecanos, Spilecki, Tang and Wright, Section 3}. Their rank-sensitive construction and \href{https://arxiv.org/html/2607.27117v1}{the observable concentration estimate of the same authors, Proposition 4.7} motivate our measurement. The high-confidence issue in the height-dependent version is discussed in footnote 6 of the latter paper.

\subsection{Splitting the representation}\label{splitting-the-representation}

Keep the first \(K\) rows \(\mu\) of \(\lambda\) and put the remaining rows in \(\nu\). Let \(b=|\nu|\), \(m=N-b\) and \(h\) be the height of \(\mu\). There is a fixed isometric intertwiner

\[                     V_\lambda^d\longrightarrow
                          V_\mu^d\otimes V_\nu^d .\]

Indeed the transposed diagrams satisfy \(\lambda'=\mu'+\nu'\) componentwise. The highest weight sum occurs in the tensor product by tensoring highest weight vectors, in a dimension large enough for the transposes. Transposing back preserves the multiplicity by the symmetric group restriction rule, since twisting by sign on the full group twists both factors by sign. Equivalently this is the row-union case of the Littlewood-Richardson rule. The polynomial identity holds for the original dimension because all three original diagrams fit. Thus applying the same matrix on all \(N\) slots is respected by the split, including positive nonunitary matrices by diagonalization.

Realize \(V_\nu^d\) inside \(b\) ordinary slots. The operator \(\sum_{j=1}^b P_j\) for a rank-one projection \(P\) on each successive slot has norm there at most \(\nu_1\). One way to see this is the Young construction with antisymmetry down columns. A column can contain the specified direction at most once. The assertion also follows from the weights of semistandard tableaux. Empty diagrams give scalar spaces and zero sums.

Embed \(V_\mu^d\) into the symmetric power of \(m\) registers of dimension \(dh\). To do so, append \(V_\mu^h\) in a fixed unit vector and use the normalized invariant vector of \(S_\mu\otimes S_\mu\). This invariant exists since the permutation irreducibles admit real orthonormal forms. Interleaving the two sets of slots gives a symmetric state. For any matrix \(A\), applying \((A\otimes I_h)^{\otimes m}\) implements its action in \(V_\mu^d\). No claim of independent copies after the split is necessary.

\subsection{A Gaussian measurement}\label{a-gaussian-measurement}

On the symmetric power perform the measurement whose density at \(z\in\mathbb C^{dh}\) with respect to standard complex Gaussian probability is

\[                    |z^{\otimes m}\rangle\langle z^{\otimes m}|/m! .\]

The Gaussian moment identity gives the identity on the symmetric subspace, since the \(m!\) Wick pairings sum to \(m!\) times symmetrization. More generally, weighting by \(\exp(z^*D z)\) with \(D<I\) yields

\[             \det(I-D)^{-1}\big((I-D)^{-1}\big)^{\otimes m}\]

on that subspace. This follows by changing Gaussian covariance. Write \(z\) as a \(d\) by \(h\) matrix \(Z\) with the two factor indices and record

\[                              X=ZZ^*-hI .\]

The unused \(b\) systems are discarded. For analysis only let \(Y\) be the sum of their one-slot reduced states conditional on \(\lambda,z\). Set \(Y=0\) for \(b=0\). Then

\[         Y\succeq0,\quad \operatorname{tr}Y=b,\quad
         \|Y\|_{\rm op}\le\nu_1\le N/(K+1),\quad
         \|Y\|_F\le N/\sqrt{K+1}.                                    \tag{2}\]

This uses the column bound even after conditioning. \(Y\) is never an input to the estimator.

\textbf{Exponential estimate.} Put \(H_*=\min(r,K)\) and let \(A\) be Hermitian, \(|t|\|A\|_{\rm op}\le 1/2\). Then

\[ \begin{aligned}
 &\mathbb E\exp\{t\operatorname{tr}A(X+Y-N\rho)\}\\
 &\quad\le\exp\{C t^2 (N\operatorname{tr}\rho A^2
                                      +H_*\operatorname{tr} A^2)\}.
 \end{aligned}\tag{3}\]

Conditionally, \(\exp(t\operatorname{tr}AY)\) is at most the conditional expectation of \((e^{tA})^{\otimes b}\) by scalar Jensen in the spectral measure of the sum of slot observables. This positive operator is bounded above by \(((I-tA)^{-1})^{\otimes b}\). Integrate the measured part using \(D=t A\otimes I_h\). The scalar factor

\[            e^{-th\operatorname{tr} A}\det(I-t A)^{-h}
               \le e^{C h t^2\operatorname{tr} A^2}\]

pays only for the retained height. The same inverse matrix now acts on \textbf{both} sides of the split. Summing the sectors with their probabilities gives exactly \((\operatorname{tr}\rho(I-tA)^{-1})^N\) for that part. Use \((I-tA)^{-1}\preceq I+tA+2t^2 A^2\) and \(1+x\le e^x\) to prove (3). In particular a Taylor expansion for both signs bounds the variance of the centered linear functional by a constant times the coefficient in (3).

\subsection{The number of boxes lost}\label{the-number-of-boxes-lost}

For \(K=\lceil 10\sqrt N\rceil\),

\[                         \Pr\{b\ge l\}\le C e^{-l}                     \tag{4}\]

for \(l\ge1\). To see this, take the columns of height greater than \(K\). Their total size \(u\) is at least \(b\). If their heights are \(h_1,\ldots,h_j\), the entire isotypic space lies in the span of the subspaces antisymmetric on disjoint groups of slots of these sizes. Indeed the Young construction with column antisymmetrization last gives one copy of the matrix representation. Permuting its slots spans the whole isotypic component.

Each of these subspaces reduces \(\rho^{\otimes N}\), since the antisymmetrizers commute with equal tensor powers. In each eigenspace the dimension of a span is bounded by the sum of the dimensions. Thus the probability of their span is bounded by the sum of their probabilities, even though the projections need not commute with each other. A group of size \(h_i\) costs at most \(1/h_i!\) by the elementary symmetric function of the eigenvalues. The number of ordered disjoint groups is at most \(N^u/\prod_i h_i!\). There are at most \(2^u\) compositions of \(u\). Consequently the bound for a given \(u\) is at most \((2e^2 N/K^2)^u\). Sum over \(u\ge l\) to get (4).

Use \(\operatorname{tr}O_0 X/N+\operatorname{tr}(O)/d\) as the actual answer. For \(x=\log(8M/\delta)\) the simultaneous error has order at most

\[           \sqrt{x/N}+\frac{\sqrt{\min(r,\sqrt N) F x}}N+\frac xN       \tag{5}\]

with failure at most \(\delta\). Apply Chernoff to (3) with \(\|O_0\|_{\rm op}\le2\) and use a union bound. Removing \(Y\) costs at most \(2b/N\) for the whole list by (4). The middle term of (5) is bounded by a constant times \(\varepsilon\) once either \(N\ge\sqrt{rFx}/\varepsilon\) or \(N\ge (Fx)^{2/3}/\varepsilon^{4/3}\). This proves the uncapped upper bound with one measurement that need not know the rank, accuracy, list length or confidence.

\subsection{What if the measurement keeps every box?}\label{what-if-the-measurement-keeps-every-box}

Write \(\ell\) for the random full height and take \(h=\ell\), \(m=N\). For \(Z_A=\operatorname{tr}A(X-N\rho)\),

\[   \log\mathbb E e^{tZ_A}
       \le C t^2\big(N\operatorname{tr}\rho A^2+
                                 \mathbb E\ell\,\operatorname{tr} A^2\big)
                \quad (|t|\|A\|_F\le c).                              \tag{5a}\]

For rank-one projections this gives the expected-height variance scale and order \(1/N\) exponential scale for the normalized answer, as anticipated in \href{https://arxiv.org/html/2607.27117v1}{Pelecanos et al., footnote 6}. It does not improve the simultaneous operator norm guarantee discussed there.

Indeed leave the random determinant penalty on the left in (3). Then

\[  \mathbb E\exp(2tZ_A-C t^2\ell\operatorname{tr}A^2)
                        \le \exp(C t^2 N\operatorname{tr}\rho A^2).\]

Apply Cauchy-Schwarz to restore the penalty. We need only \(\log\mathbb E e^{u\ell}\le(e^u-1)\mathbb E\ell\) for \(u\ge0\).

By the Robinson-Schensted-Knuth correspondence \(\ell\) has the law of the longest strictly decreasing subsequence in \(N\) independent draws from the eigenvalue list. Indeed the insertion and recording tableaux of shape \(\lambda\) give the Schur polynomial in those eigenvalues times \(\dim S_\lambda\), the sector probability. See also \href{https://arxiv.org/html/2410.21417}{Lovitz and Lowe, Lemma 2.7}. Let \(\ell_i\) be the length after deleting draw \(i\). The differences belong to \(\{0,1\}\) and sum to at most \(\ell\) since every essential draw lies on any one maximizing subsequence. Put \(g(u)=\log\mathbb E e^{u\ell}\). The entropy \(\operatorname{Ent}(W)=\mathbb E W\log W-\mathbb E W\log\mathbb E W\) of \(W=e^{u\ell}\) is at most the sum of its expected one-coordinate entropies. This follows by the chain rule for relative entropy of the law tilted by \(W\) against the product law, using convexity to condition on all other coordinates instead of just preceding ones. Bound each conditional entropy by the conditional mean of \(W\log(W/b)-W+b\) at \(b=e^{u\ell_i}\). Summing and dividing by \(\mathbb E W\) gives

\[             ug'-g\le (u-1+e^{-u})g'.\]

Thus \(g(u)/(e^u-1)\) is nonincreasing, proving the bound at its limit from zero.

The squared Gaussian radius conditional on the diagram and direction has gamma law with shape \(N+d\ell\) and rate one by homogeneity. Replacing it by its conditional mean gives the normalized-direction estimator of \href{https://arxiv.org/html/2511.15806}{Pelecanos et al., Figure 11}. To compare ancillas, twirl the appended vector in the ancillary diagram by Haar \(U(h)\). Irreducibility gives the maximally mixed state there, as in their (26). This leaves the joint law of the radial variable and the output matrix unchanged since the right unitary action on the Gaussian matrix preserves both the Gaussian measure and its product with its adjoint. Jensen preserves (5a). For general observables (5a) requires a Frobenius cutoff on \(t\). This is why we used the different measurement in (5).

\section{How to handle arbitrarily long lists}\label{sec:2}

A direct union bound over observables sees \(d^2\) real parameters. We can instead charge \(d\) times the squared Frobenius norm of the question. A large truncation error in trace is now harmless as long as the conditional mean of the discarded part has small Frobenius norm.

Take \(N\ge d\) and \(K=\lfloor N/d\rfloor\). Write \(E=X+Y-N\rho\) and take a centered Gaussian \(G\) in the real Hilbert space of Hermitian matrices, with covariance \(I/d\) in the trace inner product. For an absolute constant \(B\), the event \(\|G\|_{\rm op}\le B\) has probability at least \(1/2\). Indeed each quadratic form at a fixed unit vector has variance \(1/d\), so the \(1/4\)-net proof on the complex unit sphere costs at most \(9^{2d}\) points.

For any \(0<t\le 1/(2B+4)\), integrate (3) on \(\|G\|_{\rm op}\le B+2\) against the unrestricted Gaussian law \(\pi\). Since \(Kd\le N\), the expectation of that integral of \(\exp(t\operatorname{tr}GE)\) is at most \(\exp(CNt^2)\). By Markov\textquotesingle s inequality, with probability at least \(1-\delta\) the integral is at most \(\exp(CNt^2)/\delta\).

Work on this single event. For every Hermitian \(A\) of norm at most two, let \(\pi_A\) be the law of \(G+A\) given \(\|G\|_{\rm op}\le B\). It has mean \(A\) by symmetry, lies inside the integration domain, and has relative entropy from \(\pi\) at most \(\log 2+d\|A\|_F^2/2\) by the ratio of Gaussian densities. Take the logarithm of the integral and apply Jensen after changing measure to \(\pi_A\). This yields, simultaneously,

\[        t\operatorname{tr}AE\le CNt^2+\log(2/\delta)+d\|A\|_F^2/2 .
                                                                        \tag{6}\]

Both signs are available. In particular for \(\|A\|_F^2\le 2f\) and \(N\) at least a large constant times \(d f+\log(2/\delta)\), take \(t\) of order \(\sqrt{(d f+\log(2/\delta))/N}\). The supremum of \(|\operatorname{tr}AE|/N\) is then of that same order.

\subsection{One measurement for every parameter choice}\label{one-measurement-for-every-parameter-choice}

The rank need not be supplied even to the decoder. Make (6) simultaneous for the integer values \(f=1,\ldots,d\) by using failure \(\delta/(4d)\) for each. The extra \(\log(4d)\) is absorbed by \(df\). Answer by the same trace-corrected linear rule as in (5), clipping answers to \([-1,1]\). On a common event the uniform error is bounded by

\[           C\sqrt{(d\min(h,F)+\log(4/\delta))/N}.                     \tag{7}\]

Here \(h\) is the \textbf{observed} retained height. We may assume the bound without \(C\) is small, as clipping handles the other case.

For \(F\le h\), take \(f=\lceil F\rceil\) and \(A=O_0\). Removing \(Y\) costs at most \(\sqrt{F/(K+1)}\le\sqrt{dF/N}\) by (2). For \(F>h\) the small-error assumption implies \(h<K\), since \(dK\ge N/2\). Thus \(Y=0\). Let \(P\) project onto the positive space of \(\Delta=ZZ^*/N-\rho\). It has rank at most \(h\) since the quadratic form is nonpositive on the kernel of \(ZZ^*\). Applying (6) to \(P\) at \(f=h\) bounds \(\operatorname{tr}\Delta_+\) by the right side of (7) plus \(h^2/N\), which it absorbs. For the trace use (3) at \(A=I\) with \(H_*d\le N\) and add \(hd/N\). Outside probability \(\delta/4\) this gives the same order for \(|\operatorname{tr}\Delta|\). Hence \(\|\Delta\|_1=2\operatorname{tr}\Delta_+-\operatorname{tr}\Delta\) has that order too. Pair with \(O_0\), which annihilates the scalar correction. This proves (7).

Use half the copies with each cutoff, omitting the uniform record when its half has fewer than \(d\) copies. For a fixed list read the uniform record when \(\log(2M)\ge d\min(h,F)\), and the finite-list record otherwise. Evaluate \(F\) directly from the list, increasing it to one if necessary. A failure budget split covers both records regardless of the choice. The uniform cost never exceeds (1) since \(h\le r\). On choosing the finite record with both halves available, the list cap is inactive, so (5) suffices. If the uniform record was omitted and the cap is active, the premise of having a sufficiently large multiple of (1) is impossible. For simultaneous accuracy on every question use the uniform record alone. Thus the same measurement works without advance knowledge of rank, list size, norm bound, accuracy or confidence. The guarantee for lists remains pointwise in the list, with no union over choices based on the answers.

\subsection{How expensive are small eigenvalues?}\label{how-expensive-are-small-eigenvalues}

A full-rank state can put almost all its mass on a few directions. Write \(B_k\) for (1) with \(r=k\), \(L_k\) for its logarithmic factor and let \(p_1\ge\cdots\ge p_d\) be the eigenvalues. Consider the larger class

\[                   \sum_{i>k} p_i\le\tau,\quad 0\le\tau\le1 .\]

The observer knows the class but need not know its leading subspace. For this extension the measurement may use the class parameters and the target accuracy. It is still made before seeing the questions.

\textbf{Proposed tail theorem.} For \(\tau\le c_0\varepsilon\) the optimal copy order is \(B_k\). For \(\tau\ge C_0\varepsilon\) it is

\[ B_k+\frac{\tau L_d}{\varepsilon^2}
       +\frac{\tau^{1/3}(F L_d)^{2/3}}{\varepsilon^{4/3}} .             \tag{8}\]

Here \(c_0>0\) is sufficiently small and \(C_0\) sufficiently large. Between these ranges \(B_k\) is a lower bound and (8) an upper bound. For instance a small but resolvable tail can cost the cube root of its mass times the full-rank cost of the second term in (1). The power comes from having fewer copies of the tail but needing less accuracy on each normalized answer.

\textbf{Two separate lower bounds.} Rank at most \(k\) already costs \(B_k\). For the other two terms take a known unit vector \(v\) and

\[             \rho=(1-\tau)vv^*+\tau\sigma,\quad \sigma v=0 .\]

This belongs to the class. An observer with copies of \(\sigma\) can simulate \(N\) inputs by independent coins, using a fresh copy on each success. A budget of \(\lceil 2N\tau\rceil\) succeeds except with probability \(\exp(-\Omega(N\tau))\), negligible compared with \(\delta\) by the first lower bound when \(\tau\ge C_0\varepsilon\). A fixed number of independent runs and medians absorb the extra error even at \(\delta=1/3\). Use centered questions on the complement scaled by one half and extended by zero. This preserves both norm restrictions. Answers divided by \(\tau/2\) estimate the original expectations after restoring their known scalar parts.

Thus \(N\tau\) must pay the full-rank cost at accuracy \(2\varepsilon/\tau\) in dimension \(d-1\) with squared norm parameter \(\min(F,d-1)\). For \(d\ge3\) these dimension changes affect only constants. At full rank the second branch of the minimum in (1) can always be used up to constants. At accuracy \(u\) it exceeds the first branch only when \(F L_d>d^3u^2\), in which case it is at most \(L_d/u^2\) since \(F\le d\). Dividing the resulting lower bound by \(\tau\) proves the claim. For \(d=2\) the first lower bound covers (8).

\textbf{Short lists.} Suppose \(\log(2M)\le dk\) and \(\log(2M)\le dF\). Put \(x=\log(8M/\delta)\), comparable to both logarithmic factors. The measurement in (5) is enough when \(k\ge\sqrt N\), since the cap \(\sqrt N\) then applies even at full rank. Otherwise take

\[                     K=k+\lceil 10\sqrt{N\tau}\rceil.\]

The discarded count still satisfies (4). Indeed in the random word for the diagram order the tail letters first in the alphabet. Deleting the largest \(k\) letters of the alphabet leaves the insertion tableau for the tail subword. This follows directly by row insertion, since a bumped letter outside the smaller alphabet never changes any smaller entry. Strict increase down columns removes at most \(k\) boxes per column. The discarded count is at most the number of boxes in the tail diagram below row \(K-k\). Conditional on its length \(m\) this is the diagram of \(m\) independent normalized tail draws. Repeat the column argument for (4), retaining the falling factorial \((m)_u\) for the ordered choices of \(u\) positions. Its expectation is at most \((N\tau)^u\). This gives the same geometric series for positive \(\tau\), with the zero case immediate.

By (3) the additional error beyond (5) with \(r=k\) is at most a constant times \((N\tau)^{1/4}\sqrt{Fx}/N\). This gives exactly the last cost in (8). For \(\tau\le c_0\varepsilon\) use just \(K=k\). The discarded count is at most the length of the tail subword, at most \(2N\tau+O(x)\) except with probability at most \(\delta/4\) by a binomial tail. This suffices for \(B_k\).

\textbf{Long lists.} If \(\log(2M)\ge dF\) and \(F\le k\), the uniform guarantee already works at cost \(B_k\) for every state. It remains to treat \(k\le F\) and \(\log(2M)\ge dk\). Now \(B_k\) pays for uniform accuracy \(\gamma=\varepsilon/100\) on all observables of rank at most \(2k\) and norm at most two, using (7) with the squared norm parameter capped at \(d\) after rescaling. This applies at full state rank since \(N\) is a large enough multiple of \((dk+\log(1/\delta))/\varepsilon^2\). Allocate separate equal blocks of copies for this step and the next.

From this first record select a rank-\(k\) projection \(P\) maximizing the predicted mass. Put \(Q=I-P\). Comparing with the true leading projection gives \(\alpha=\operatorname{tr}Q\rho\le\tau+2\gamma\). For every question write

\[                O=\operatorname{tr}(O)I/d+
                  (O_0-QO_0Q)+QO_0Q .\]

The middle term has rank at most \(2k\) since its compression to \(Q\) vanishes. Its norm is at most three by writing it as \(O-QOQ\) minus the scalar part times \(P\), so scale it by one half for the uniform estimate. Its error is at most \(2\gamma\). When \(\tau\le c_0\varepsilon\) the remaining term has expectation at most \(2\alpha\) in modulus and may be dropped.

Otherwise measure \(\{P,Q\}\) on the second block. Record the fraction \(\widehat\alpha\) of \(Q\) outcomes and use the full-rank shadow protocol on the successful copies of \(Q\rho Q/\alpha\), doing nothing at zero successes. The list has yet to arrive. With failure probability at most \(\delta/4\) we have \(|\widehat\alpha-\alpha|\le\gamma\) by Hoeffding. Ignore the tail when \(\widehat\alpha\le4\gamma\). Else \(\widehat\alpha\) and \(\alpha\) are comparable. Answer the compressed questions divided by two, then multiply by \(2\widehat\alpha\). Each scaled question obeys both original norm restrictions. Accuracy \(c'\varepsilon/\alpha\) for sufficiently small absolute \(c'\) suffices. The required number of successes is at most a constant times

\[      \frac{\alpha^2 L_d}{\varepsilon^2}
             +\frac{\alpha^{4/3}(F L_d)^{2/3}}{\varepsilon^{4/3}} .\]

This fits because the number available is of order \(N\alpha\) and \(\alpha\le\tau+2\gamma\). Conditional on the first record and success positions the compressed list is fixed for the new experiment. Use failure probability \(\delta/4\) in each shadow estimate. This proves (8), including the uniform case by the uniform estimates on both blocks. If the list parameters are unknown, run the short and long list measurements on separate constant fractions of the copies and choose the appropriate record at decoding.

\textbf{Where is the transition?}

Fix \(0<\eta<1\). The low cost \(B_k\) holds for every \(\tau\le(1-\eta)\varepsilon\). For every list size and every allowed \(F\), the cost in (8) holds for every \(\tau\ge(1+\eta)\varepsilon\). Constants may depend on \(\eta\). For \(M\le1/\delta\) we close the entire window in (10).

For short lists take \(K=k\) and output

\[      (1-b/N)\operatorname{tr}(O)/d+\operatorname{tr}(O_0 X)/N .\]

The only missing term besides the centered fluctuation from (3) is \(\operatorname{tr}(OY)/N\), bounded by \(b/N\) by (2). This explains the factor \(1-b/N\). With the original scalar correction a centered observable can have norm nearly two. The tail count bounds \(b\) from above and Hoeffding gives \(b/N\le\tau+\eta\varepsilon/2\) with failure probability at most \(\delta/2\) at the claimed cost. Give the other half of the slack to (3), using a union bound. When \(k\ge\sqrt N\) use (5) as before. For long lists simply estimate \(O-QOQ\) and drop \(QOQ\). The former has rank at most \(2k\) and norm at most two. The latter costs at most \(\alpha\). Take \(\gamma=\eta\varepsilon/8\). As before the case \(F\le k\) needs no truncation on long lists.

For the lower bound apply the next result with \(u=\varepsilon/\tau\) on the complement of the known ray in the earlier simulation. Extend each reflection by \(-1\) on the ray, preserving the centered budget, and subtract that known contribution. Thus \(N\tau\) pays the full rank cost at \(u\le 1/(1+\eta)\). For bounded \(F\), \(B_k\) already covers (8).

\subsection{A lower bound up to error one}\label{a-lower-bound-up-to-error-one}

Here is a second proof of the lower bound in (1), also covering large errors. We use \(u\) for the requested accuracy. For \(F\ge4\) and any fixed \(0<\xi<1\), (1) holds up to constants depending only on \(\xi\) throughout \(0<u\le1-\xi\). The upper bound for large errors follows by using a sufficiently small constant accuracy. For smaller \(F\) the original small-error statement suffices. Large errors require care there. For example at \(F=1\) the spectral diameter is at most \(\sqrt2\), so error \(1/\sqrt2\) costs no copies.

The strategy of hiding one question among many is due to \href{https://arxiv.org/html/2610.18031v1}{Svetlichnyy, Sections 5 and Appendix E}. We change the distribution of states. Weighting an unnormalized state by its trace to the power \(N\) cancels all \(N\) denominators. This lets us control the logarithm of \textbf{every} outcome density by counting the boxes in the first row. No harmonic expansion of the conditional law is needed.

\textbf{The precision term.} Write \(H=\min(\log(2M),d\min(r,F))\). Two rays separated by an angle with sine \((1+\xi/2)u\) and the reflection distinguishing them give the \(\log(1/\delta)/u^2\) bound by binary discrimination. The positive eigenspace of the difference is one dimensional. It remains to pay \(H/u^2\) when \(H\) is large.

Take \(m\asymp \min(d,H)\) and \(s\asymp H/m\) with \(m+s\le d\), \(s\le r\), \(4s\le F\) and \(s/m\) sufficiently small depending on \(\xi\). For instance take \(m=\lfloor\min(d/2,H)\rfloor\) and \(s=\max(1,\lfloor c_\xi H/m\rfloor)\). There are \(J=\lfloor\exp(c'_\xi ms)\rfloor\le M\) rank-\(s\) projections \(P_i\) in dimension \(m\) with \(\operatorname{tr}(P_iP_j)\le\beta s\) for distinct indices, where \(\beta=\xi/8\). Indeed generate the columns of a random orthonormal frame successively. Conditional on the past, squared projection on a fixed \(s\)-space is dominated by \((E_1+\cdots+E_s)/(E_1+\cdots+E_{m-s})\) for independent mean one exponentials, by diagonalizing the compression and normalizing a complex Gaussian. Exceeding \(\beta/2\) has probability at most \(\exp(-c_\xi''m)\) by exponential tails. To exceed \(\beta s\) in total requires at least \(\beta s/2\) such events. Multiply the conditional bounds on each specified subset and sum over \(2^s\) subsets, then over pairs.

For \(u\) bounded below use the state \(P_i/s\) and ask every \(2P_j-I\). The correct answer wins by more than \(2u\). Even given purifications in dimension \(ms\), the average success in identifying a uniform index from \(N\) copies is at most \(\binom{ms+N-1}{N}/J\). Compress the decoder effects to the symmetric space and bound each success by its trace. Thus \(N\gtrsim ms\), since \(x\log(e(1+1/x))\) tends to zero at zero.

For \(u\le1/16\) choose isometries \(U_i\) onto these spaces and an isometry \(V\) into the spare \(s\) dimensions. Use instead the uniform state on the image of \(\sqrt{1-p}V+\sqrt p\,U_i\), with \(p=64u^2\). Ask reflections in the images of \((V+U_j)/\sqrt2\). Writing \(A=U_j^*U_i\), the expected answer is

\[ -p+p\|A\|_F^2/s+2\sqrt{p(1-p)}\operatorname{Re}\operatorname{tr}(A)/s .\]

The correct index wins by more than \(2u\) by Cauchy-Schwarz. Purify by applying the isometry to half of a fixed maximally entangled vector. Each purified copy has a common component of squared length \(1-p\) and a remainder in dimension \(ms\). Project the product onto at most \(l=\lceil100Np\rceil\) remainder slots in the symmetric decomposition. The squared loss is at most \(1/100\) by Markov, hence success on the normalized projections is still above one half. Their span has dimension at most \(\binom{ms+l}{l}\) by summing symmetric dimensions. Thus \(Np\gtrsim ms\), as needed.

\textbf{The geometric term.} Take \(m=\lfloor F\rfloor\), \(s=\min(r,m)\), and work in these \(m\) dimensions. We can assume

\[                         m s u^2\ge C_\xi L .\]

Otherwise the precision bound covers the geometric term. For \(r>m\) use \((F L/u^2)^{2/3}\lesssim_\xi L/u^2\) in that case. Take a uniform subspace \(W\) of dimension \(h=\lfloor \xi m/8\rfloor\), write \(P\) for its projection and put

\[  \alpha=h/m,\quad p=\alpha+(1+\xi/2)u,\quad
  T=(p/h)P+((1-p)/(m-h))(I-P).\]

The eigenvalues of \(T\) are comparable to \(1/m\) with gap \(O_\xi(u/m)\). Form \(Y=T^{1/2}G\) for an \(m\) by \(s\) standard complex Gaussian matrix. Put \(Z=\operatorname{tr}YY^*\). Reweight the draws conditional on \(W\) by \(Z^N/\mathbb E Z^N\), then supply copies of \(\rho=YY^*/Z\).

Except with probability at most \(C\exp(-c m s u^2)\) we have \(\operatorname{tr}P\rho\ge p-\xi u/8\). Before reweighting this follows from relative deviation bounds for the two independent sums of \(hs\) and \((m-h)s\) exponentials. Reweighting only helps. Conditional on their sum, the fraction in the first group is independent of that sum by the gamma density, and the weight and signal are both increasing in the fraction.

For an independent uniform projection \(P'\) of the same rank, \(\operatorname{tr}P'\rho\le\alpha+\xi u/8\) with the same exception bound. To see this, condition on \(W\) and the two block lengths. The two normalized blocks are still independent uniform unit vectors in dimensions \(hs,(m-h)s\). For fixed \(P'\) the reading is a bounded Lipschitz quadratic in their weighted sum. Concentration on these spheres gives the claimed tail about its conditional mean. The mean is \(\operatorname{tr}P'B\) for a convex combination \(B\) of \(P/h\) and \((I-P)/(m-h)\). As a function of the Haar rotation defining \(P'\) this is \(O_\xi(1/\sqrt m)\)-Lipschitz in Hilbert-Schmidt norm, by \(\|B\|_F\). Its mean is \(\alpha\). For both assertions use \href{https://arxiv.org/pdf/1210.2681\#page=13}{Meckes and Meckes, Corollary 17}, taking first columns of independent Haar unitaries for the spheres. All constants here may depend on \(\xi\).

\textbf{Information in the record.} Let \(R\) be the record, refined by the Schur diagram \(\lambda\) of the \(N\) copies. This does not change its original law since each tensor power is block diagonal. We will show

\[      I(W;R)\lesssim_\xi (u^2/m)N(\sqrt N+N/s).                  \tag{9}\]

Here \(I\) denotes relative entropy of the joint law from the product of its marginals. The conditional mean input to the measurement is

\[    \frac{T^{\otimes N}}{\mathbb E Z^N}
      \sum_{\pi\in S_N}s^{\#\mathrm{cycles}(\pi)}\pi .\]

Indeed expand the Gaussian moment, pairing entries with conjugates. Indices of the \(s\) columns must agree around each cycle. The sum is central in the permutation algebra and acts by a nonnegative scalar on each sector. The normalizer and diagram probabilities are independent of the rotation.

On a sector of positive weight write \(f(W)\) for the conditional density of any refined outcome against the trace measure of the measurement. Up to a fixed positive factor it is \(\operatorname{tr}M T^{\otimes N}\) with positive effect density \(M\) in this sector. Put

\[   D=(T^{\otimes N})^{1/2}M(T^{\otimes N})^{1/2}/
                            \operatorname{tr}M T^{\otimes N}\]

and let \(A\) sum its one-slot marginals. Then \(\operatorname{tr}A=N\) and \(\|A\|_{\rm op}\le\lambda_1\) by the column argument in (2). Along a unit speed rotation,

\[   |(\log f)'|=|\operatorname{tr} A T^{-1/2}T'T^{-1/2}|
                  \lesssim_\xi u\sqrt{N\lambda_1}.\]

Indeed \(\|T'\|_F\lesssim_\xi u/m\). The path bound implies a chordal bound up to \(\pi/2\) by diagonalizing the relative unitary and using principal angles.

For \(X=\log f\) the same Haar concentration gives \(\log\mathbb E e^{t(X-\mathbb E X)}\le C_\xi t^2 u^2 N\lambda_1/m\). For instance symmetrize with an independent copy by Jensen, then integrate the Gaussian tail for its even moments and sum the exponential series. Write \(q=f/\mathbb E f\). The conditional relative entropy \(\mathbb E q\log q\) is at most \(\log\mathbb E q^2\) by Jensen, bounded by the preceding estimate at \(t=2\). Average over outcomes.

Finally \(\mathbb E\lambda_1\lesssim_\xi\sqrt N+N/s\). Conditional on the block lengths, \(\mathbb E\|\rho\|_{\rm op}\lesssim_\xi1/s\). Each block direction reshaped as a matrix has expected squared operator norm \(O_\xi(1/s)\) by representing it as a normalized Gaussian. Indeed its unnormalized expected squared norm is \(O(m+s)\) by a \(1/4\)-net on both spheres and integration, and its independent squared radial factor has mean of order \(ms\). For fixed \(\rho\) of norm \(b\), the probability of first row at least \(l\) is at most

\[ \binom Nl [z^l]\prod_i(1-z p_i)^{-1}
       \le \binom Nl (2e\max(b,1/l))^l\]

where \(p_i\) are its eigenvalues. Use the span symmetric on some \(l\) slots as in (4) with rows and columns exchanged. The trace on the symmetric slots sums over occupations. Evaluate the generating function at \(z=\min(1/b,l)/2\) where it is at most \(e^{2z}\). Above a large multiple of \(\sqrt N+Nb\) the bound is geometric. This proves (9).

\textbf{Decoding.} In the confidence experiment ask the reflection \(2P-I\). Threshold halfway between the two predicted answers. The two high probability intervals above are separated by more than \(2u\) after conversion to reflection answers. Under the joint law of \(W,R\) and under independent marginals the two errors are at most \(\delta+C\exp(-c m s u^2)\). The guarantee applies by conditioning on the state and list before the measurement. Binary data processing therefore gives \(I(W;R)\gtrsim\log(1/\delta)\) by taking \(C_\xi\) large, including a constant gap at \(\delta=1/3\).

For lists, insert \(W\) at a uniform random position among \(M-1\) independent subspaces, all with the same law. A union bound gives successful identification with probability above \(3/5\). Under independent marginals the chance is \(1/M\), since the index is hidden. Adjoining the independent randomness and forming the list cannot increase the divergence. Thus \(I(W;R)\gtrsim\log M\) for large \(M\). Here \(\log(2M)\) is below the list cap since \(msu^2\ge C_\xi L\). Combining with (9) gives exactly the geometric term in (1) up to constants, using \(s\asymp\min(r,F)\). This completes the proof.

\subsection{The transition at high confidence}\label{the-transition-at-high-confidence}

Let \(B_k(x)\) denote (1) at error \(x\), with \(B_k(0)=+\infty\). Write \(G(\tau)\) for (8) and \(l=\log(1/\delta)\). In the whole range \(\varepsilon/2\le\tau\le C_0\varepsilon\) set \(\Delta=(\varepsilon-\tau)_+\). The optimal number of copies satisfies

\[ \begin{aligned}
 N&\gtrsim B_k(\varepsilon)+
                \min\{B_k(\Delta),(F l)^{2/3}/\varepsilon\},\\
 N&\lesssim \min\{B_k(\Delta),G(\tau)\}.
 \end{aligned}                                                     \tag{10}\]

In particular these bounds match for \(M\le1/\delta\) throughout the transition, including \(\tau=\varepsilon\). Indeed then both logarithmic factors are comparable to \(l\), and \(l/\varepsilon\) is covered by \(B_k(\varepsilon)\). The upper estimate follows from the proof for small tails above with slack \(\Delta\) throughout, using the full estimate when \(\Delta=0\). Here the constants are absolute. In the short-list proof pay \(B_k(\Delta)\) for (3) and Hoeffding. In the long-list proof take \(\gamma=\Delta/8\).

For the converse, ask the \textbf{same} random reflection on the tail in every question. A measurement with few copies cannot exclude both possible signs of the tail, even if the rest of the state changes between signs. Thus the remaining state must itself be predictable to accuracy about \(\Delta\).

\textbf{A sign lemma.} In dimension \(m=2h\) take a uniform rank-\(h\) projection \(P\) and its complement \(Q\). Give the observer \(n\) copies of \(P/h\) or \(Q/h\) before revealing \(P\). Read the Schur diagram first. Conditional on a diagram with width and height at most \(w\) where \(3w\le h/2\), the two posterior densities of \(P\) given an outcome have overlap at least

\[                         \tfrac12\exp(-C n w/m).\]

Overlap means the integral of their pointwise minimum against uniform measure. Importantly the effects giving the two outcomes can be \textbf{different}. Each must be nonzero on that sector. The proof uses the same balanced subspaces and inclusion principle as \href{https://arxiv.org/html/2610.18031v1}{Svetlichnyy, Sections 9 and 10}. Here the question is noiseless. We compute the mixed moment of opposite signs directly.

The diagram \(\lambda\) of these copies is independent of the subspace and sign. Within this sector the conditional state is the normalized projection onto \(V_\lambda^h\otimes S_\lambda\) in the selected space by unitary invariance. Write

\[                C_\lambda(b)=\prod_{(i,j)\in\lambda}(b+j-i).\]

For any nonzero outcome in the sector its density relative to the mean record law under the plus sign for this pair is

\[ f(P)=\frac{C_\lambda(m)}{C_\lambda(h)}
                         \operatorname{tr}(B P^{\otimes n}),\]

where \(B\) is positive of trace one supported on the sector. The minus density \(g\) uses \(Q\) and an arbitrary second effect \(B'\). This follows by normalizing the measurement effect by its trace, since the ratio of unitary representation dimensions is the content product ratio by the hook formulas. The calculation applies to effect densities against the trace measure as well.

Here is the essential distinction between repeated and opposite signs. On tensoring \(a\) copies of the sector, average the product of the normalized projection operators in this density over the common rotation. On a constituent \(\mu\) of the combined \(an\) slots the resulting scalars are

\[ \begin{aligned}
 \text{all equal }(a=2,3)&\quad
      \left(\frac{C_\lambda(m)}{C_\lambda(h)}\right)^a
                            \frac{C_\mu(h)}{C_\mu(m)},\\
 \text{opposite }(a=2)&\quad
                            \frac{C_\lambda(m)^2}{C_\mu(m)} .
 \end{aligned}\]

For the first identity use unitary invariance as before. To verify the second, for any operator \(X\) on \(l\) slots its unitary average on the permutation factor \(S_\mu\) is

\[  C_\mu(m)^{-1}\sum_{\pi\in S_l}
            \operatorname{tr}(X\pi)\,\rho_\mu(\pi^{-1}),\]

where \(\rho_\mu\) is the permutation representation there. Indeed expand the trace by Schur-Weyl duality and apply matrix coefficient orthogonality, using \(l!\dim V_\mu^m/\dim S_\mu=C_\mu(m)\). For \(X=P^{\otimes n}\otimes Q^{\otimes n}\) every permutation crossing the two blocks gives zero since \(PQ=0\). The sum factors over the two permutation groups, each factor acting on type \(\lambda\) by \(C_\lambda(h)\) by the same formula. Normalization cancels these factors. Tracing against the corresponding product of effects of trace one now gives convex combinations of the indicated scalars.

The width and height of \(\mu\) are at most \(aw\) by the Littlewood-Richardson rule and transposition, or by the weight bound on each block and its sign twist. Thus each scalar above lies between \(e^{-E}\) and \(e^E\) with \(E=C nw/m\). Indeed every log content after removing its dimension factor is \(O(w/m)\) and the dimension factors cancel. Consequently

\[          e^{-E}\le\mathbb E fg
            \le\sqrt{\mathbb E\min(f,g)\ \mathbb E(f^3+g^3)}
            \le\sqrt{2e^E\,\mathbb E\min(f,g)} .\]

This proves the lemma. It includes the empty sector with identical constant densities.

\textbf{Recovering every head answer.} The first term of (10) is already necessary. We may assume \((Fl)^{2/3}/\varepsilon\) exceeds a large constant times \(l/\varepsilon^2\), hence \(F\) is large and \(l\ll F^2\). By nesting take \(\tau\le\varepsilon\). Take \(h=\lfloor F/32\rfloor\) and split off an \(m=2h\) dimensional tail. On the remaining space let \(\sigma\) be any state of rank at most \(k\), and ask any list \(O_j\) with centered budget \(F/2\). Extend every \(O_j\) by \(2P-I_m\). The centered budget is at most \(F/2+4m\le F\) by subtracting the head scalar. Consider inputs

\[         (1-\tau)\sigma\ \oplus\ \tau S,
              \quad S=P/h\ \text{or}\ Q/h .\]

These satisfy the tail constraint, whether or not the head eigenvalues come first.

Assume \(N\le c(Fl)^{2/3}/\varepsilon\). Repeat the given protocol a fixed number of times with coordinatewise medians to reduce its failure to at most \(\delta^2/1000\). Simulate all its inputs using \(O(N)\) head copies and \(n=\lceil C_1 N\tau\rceil\) tail copies by independent flags. Overflow costs at most \(\delta^2/1000\) by the first term of (10) and a binomial tail, choosing \(C_1\) before \(c\). Use an arbitrary output on overflow. Read the tail diagram before this simulation. This preserves the law since both tail tensor powers commute with the sector projections. With probability at least \(0.99\) the width and height are at most \(w=C_2(\sqrt n+n/h)\) by the first row estimate in the proof of (9) and the column estimate in (4). Condition on this event by sampling the diagram from its restricted law. It has the same probability for every \(P\) and either sign. Then \(3w\le h/2\) and the overlap lower bound is at least \(\delta/2\) by choosing \(c\) small, since \(n^{3/2}/m+n^2/m^2\) can be made a small multiple of \(l\).

To obtain a record from the head alone use a maximally mixed tail \textbf{within the sampled sector}. This is exactly the marginal experiment after averaging either sign over \(P\). Include the sector in the record. Conditional on any such record, the likelihoods of \(P\) under the two signs have the form in the lemma. Indeed fixing the head state contracts the joint measurement effect to a positive tail effect. Conditioning on the sector and the record normalizes it by its trace. Include independent decoder coins in the record if needed.

Here is an explicit information-theoretic decoding rule. Given the head list and record, let \(a_j(P)\) be the original answers on the extended list. Find candidate vectors \(x\in[-1,1]^M\) for which there exist two positive trace-one sector effects such that, for each sign, with conditional probability at least \(1-\delta/8\),

\[       \max_j |a_j(P)-(1-\tau)x_j\mp\tau|\le\varepsilon .\]

Use coordinatewise midpoints of the candidate ranges, returning zero for the empty set. Extrema exist by compactness and upper semicontinuity of the success probabilities in the candidates and effects, by reverse Fatou. The rule is universally measurable by projection of the Borel feasibility sets, which suffices for completed probability laws.

The true vector is a candidate except with probability at most \(\delta\) by Markov and a union bound over the two signs after conditioning. Indeed the mean failure for each is at most \(2\delta^2/(990)\). For \textbf{any} two candidates compare plus for one with minus for the other. The overlap bound exceeds twice \(\delta/8\), so both success conditions hold for at least one common \(P\). In each coordinate this bounds the first value minus the second by \(2\Delta/(1-\tau)\). Reverse their roles. Thus the midpoints estimate all head answers to \(\Delta/(1-\tau)\). By (1) this costs order at least \(B_k(\Delta)\) since the head dimension, rank cap and norm budget change at most by constant factors. At zero slack apply (1) at arbitrarily small errors. This proves (10).

For \(M\) much larger than \(1/\delta\) the transition may still depend on list size. Hiding a single decisive sign at a random position does not by itself give a list lower bound. A decoder returns a vector of guesses and need never identify that position.

%% file: main.bbl
\begin{thebibliography}{PSTW26}

\bibitem[LL24]{ll}
Benjamin Lovitz and Angus Lowe.
\newblock Nearly tight bounds for testing tree tensor network states.
\newblock arXiv:2410.21417, 2024.

\bibitem[PSTW25]{mixed}
Angelos Pelecanos, Jack Spilecki, Ewin Tang, and John Wright.
\newblock Mixed state tomography reduces to pure state tomography.
\newblock arXiv:2511.15806, 2025.

\bibitem[PSTW26]{keyl}
Angelos Pelecanos, Jack Spilecki, Ewin Tang, and John Wright.
\newblock The {Keyl-Werner} algorithm is not optimal for spectrum estimation.
\newblock arXiv:2607.27117, 2026.

\bibitem[Sve26]{svet}
Pavel Svetlichnyy.
\newblock Optimal lower bound on the sample complexity of coherent classical shadows for mixed states.
\newblock arXiv:2610.18031, 2026.

\end{thebibliography}
